\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{mathpazo,microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,array}
\usepackage[dvipsnames]{xcolor}
\usepackage{tcolorbox}

\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Undecidability of Attaining Zero-Error Capacity with Mixtures of Two Fixed Channels},pdfauthor={Nisarg Shah}}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcounter{open}
\newenvironment{open}{\refstepcounter{open}\begin{tcolorbox}[colback=MidnightBlue!3,colframe=MidnightBlue!65,boxrule=.5pt,arc=1pt,left=6pt,right=6pt,top=5pt,bottom=5pt]\textbf{Open Question \theopen.}}{\end{tcolorbox}}

\renewcommand{\ge}{\geqslant}

\renewcommand{\le}{\leqslant}

\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[1]
\setlist{itemsep=3pt,topsep=4pt,leftmargin=*}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\av}[1]{\overline{#1}}
\newcommand{\blank}{\bot}
\newcommand{\readstate}{\mathsf{read}}
\newcommand{\halt}{\mathsf{halt}}
\newcommand{\rt}{\rightarrow}
\newcommand{\up}{\uparrow}
\newcommand{\prodgraph}[2]{G^{\boxtimes #1}\boxtimes H^{\boxtimes #2}}

\title{\textbf{Undecidability of Attaining Zero-Error Capacity\\with Mixtures of Two Fixed Channels}}
\author{Nisarg Shah\\University of Toronto}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Suppose that two channels must be used in a prescribed ratio. Is their zero-error capacity attained exactly at some finite block length? We construct two fixed connected confusability graphs $G$ and $H$ and an integer $K\ge 2$ such that, for all $a$ and $b$, the strong product of $a$ copies of $G$ and $b$ copies of $H$ has Shannon capacity exactly $K^{a+b}$. Yet, given only positive integers $a$ and $b$, deciding whether some finite power of this product attains its capacity is Turing-equivalent to the halting problem. In fact, the capacity is attained exactly when the fraction $a/(a+b)$ of uses of $G$ is below a noncomputable threshold. As a corollary, the set of pairs $(a,b)$ for which the product itself has an independent set of size $K^{a+b}$ is not semilinear, which answers a question of \citet{GanzSchedules}.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:intro}

Suppose that a communication system uses one channel twice as often as another. By finite search, we can determine whether two uses of the first channel and one use of the second admit a zero-error code of a given size. We can do the same for four uses and two uses, or for six uses and three uses. If the asymptotically optimal rate is known exactly, can we decide whether some block length with this ratio attains it?

Two input letters of a finite channel are \emph{confusable} if they can lead to a common output. The \emph{confusability graph} of the channel has the input letters as vertices and an edge between every two distinct confusable letters. Every finite graph is the confusability graph of some finite channel, so we state our results for graphs, all of which are finite. The largest number of messages that can be sent without error in one use of a channel with confusability graph $G$ is the independence number $\alpha(G)$. When several channels are used together, two words are confusable if their letters are equal or confusable in every coordinate. Thus the confusability graph of the combined channel is the strong product, denoted by $\boxtimes$. We write $G^{\boxtimes n}$ for the strong product of $n$ copies of $G$, where $G^{\boxtimes 0}$ is the one-vertex graph. The \emph{Shannon capacity} of $G$, introduced by \citet{Shannon}, is $\Theta(G)=\sup_{n\ge 1}\alpha(G^{\boxtimes n})^{1/n}$. It is the zero-error capacity of the channel, measured in alphabet units. We say that $G$ \emph{attains} its capacity if $\alpha(G^{\boxtimes n})=\Theta(G)^n$ for some positive integer $n$.

\citet{Goel} proves that it is undecidable whether a given connected graph attains its capacity, even if the capacity is an integer supplied with the graph. In that reduction, the graph depends on the Turing machine. Can the problem remain undecidable when the channels are fixed in advance, and the input specifies only how they are used?

With one fixed channel, it cannot. Suppose that the input is a positive integer $a$, and we ask whether $G^{\boxtimes a}$ attains its capacity, which is $\Theta(G)^a$. Any code that attains the capacity of $G^{\boxtimes a}$ also attains that of $G$. Conversely, if $\alpha(G^{\boxtimes n})=\Theta(G)^n$, then concatenating $a$ codes of this size shows that $\alpha(G^{\boxtimes an})=\Theta(G)^{an}$. Hence, the answer is the same for every $a$, and the problem is trivially decidable. Two channels are therefore the first interesting case. The input can now specify a mixture, consisting of $a$ uses of one channel for every $b$ uses of the other. We show that this suffices for undecidability, even when the capacity of every mixture is known. Let $\N_0$ denote the set of nonnegative integers.

\begin{theorem}\label{thm:main}
There are two fixed connected graphs $G,H$ and an integer $K\ge 2$ such that $\Theta(\prodgraph{a}{b})=K^{a+b}$ for all $a,b\in\N_0$, yet deciding, given positive integers $a,b$, whether $\prodgraph{a}{b}$ attains its capacity is Turing-equivalent to the halting problem.
\end{theorem}

The graphs $G,H$ and the integer $K$ can be computed explicitly, and the input consists only of $a$ and $b$. For each positive integer $k$, finite search determines whether the $k$th power of $\prodgraph{a}{b}$ has an independent set of size $K^{k(a+b)}$. What cannot be decided is whether this ever happens. In fact, for the graphs we construct, the answer is yes exactly when $a/(a+b)<\rho$, where $\rho\in(0,1)$ is a noncomputable real number whose base-eight digits encode which Turing machines halt.

\Cref{thm:main} also has a consequence for the set of all mixtures that attain capacity without taking further powers. Consider two graphs $G,H$ and an integer $K$ such that $\Theta(\prodgraph{a}{b})=K^{a+b}$ for all $a,b\in\N_0$. An \emph{attaining schedule} is a pair $(a,b)\in\N_0^2$ with $\alpha(\prodgraph{a}{b})=K^{a+b}$, and $\cS(G,H)$ denotes the set of attaining schedules. This set contains $(0,0)$, and concatenating codes shows that it is closed under addition. A subset of $\N_0^2$ is \emph{semilinear} if it is a finite union of sets of the form $v_0+\sum_{j=1}^r\N_0v_j$ with $v_0,\ldots,v_r\in\N_0^2$. \citet{GanzSchedules} proves that every semilinear additive submonoid of $\N_0^2$ is the set of attaining schedules of some pair of graphs, and asks whether the corresponding set for a finite list of graphs can fail to be semilinear. For one graph it cannot, because every additive submonoid of $\N_0$ is finitely generated. \Cref{thm:main} shows that two graphs already suffice.

\begin{corollary}\label{cor:ganz}
For the graphs $G,H$ of \cref{thm:main}, the set $\cS(G,H)$ of attaining schedules is not semilinear.
\end{corollary}
\begin{proof}
For positive integers $a,b$, the graph $\prodgraph{a}{b}$ attains its capacity if and only if $(ka,kb)\in\cS(G,H)$ for some positive integer $k$. Suppose that $\cS(G,H)$ is semilinear. Then it is definable by a formula of Presburger arithmetic~\citep{GinsburgSpanier}. Hence, for given $a,b$, the preceding condition is a sentence of Presburger arithmetic that can be computed from $a$ and $b$. The truth of such sentences is decidable, which contradicts \cref{thm:main}.
\end{proof}

\subsection{Techniques}\label{sec:techniques}

\paragraph{Encoding the ratio in a tiling.}
We use a finite set of tiles whose rules involve only a tile and its neighbors to the right and above. Each tile specifies one of the two channels. In a periodic tiling, the fraction of tiles that specify the first channel serves as the input to a computation, which advances by one step with each row. Following \citet{Kari,KariUndecidable}, a row represents a real number by the average of its entries, and moving up one row applies an affine map to this number. The computation reads the base-eight digits of the input and accepts only the members of a sequence of rational numbers increasing to $\rho$. Every member of the sequence is the fraction realized by some periodic tiling.

\paragraph{From codes to operators.}
We encode the tile rules in two graphs using the construction of \citet{Goel}. A periodic tiling gives a code of the largest size permitted by a rank bound. The main difficulty is the converse. A code of this size gives permutations of the coordinates that describe the neighbors of each tile, but these permutations may depend on the codeword. Consequently, reading a single codeword need not give a periodic tiling. As in the work of \citet{Goel}, we recover unitary operators from the code instead. We strengthen two of the comparisons between letters so that the tiles at a site and its two neighbors must agree across the codewords being compared. This lets us transport the tiles along with the operators. We obtain two commuting unitary operators and one projection for each tile, which together satisfy the tile rules as operator identities.

\paragraph{Reading the ratio from eigenvalues.}
In this operator form, the fraction of uses of the first channel is a normalized trace. We prove that each eigenvalue contributing to this trace must itself be a number accepted by the computation. The trace is therefore an average of numbers smaller than $\rho$, which rules out every fraction that is at least $\rho$.

\subsection{Related Work}\label{sec:related}

\paragraph{Attaining Shannon capacity.}
\citet{Chen} show that every additive submonoid of $\N_0$ is the set of lengths at which some graph attains its capacity, and \citet{GanzSchedules} studies the analogous sets for several graphs. The closest prior result is the undecidability theorem of \citet{Goel}, in which the graph is part of the input. That theorem does not directly give fixed graphs. For example, suppose that we pair such a graph $G$ of capacity $K$ with the edgeless graph on $K$ vertices, which represents a noiseless channel. The largest code for $a$ uses of $G$ and $b$ noiseless uses has size $\alpha(G^{\boxtimes a})K^b$. Hence, either every mixture with $a>0$ attains its capacity or none does, and the ratio carries no information. The two proofs also have different sources of undecidability. \citet{Goel} relies on the theorem of \citet{BCV} about tailored nonlocal games. We replace it with an explicit computation by tiles, while reusing the graph construction. From \citet{Goel} we import without proof only a finite family of matrices (\cref{lem:ports}) and a pair of auxiliary graphs (\cref{lem:aux}).

\paragraph{Computability of capacity.}
\citet{BocheDeppe} prove that the zero-error capacity is not computable as a function of the transition probabilities of the channel, and note that the computability of the Shannon capacity as a function of the graph remains open. \citet{Peng} proves that, for several classes of classical multiuser channels, no algorithm approximates the capacity to a prescribed accuracy when the channel is given as input. In these results the unknown is the capacity itself. In \cref{thm:main} the capacity is known, and the question is whether it is attained.

\paragraph{Fixed instances in index coding.}
In index coding, one can similarly ask whether an optimal broadcast rate is attained at a finite message width. \citet{GanzPrimes} shows that, for every computably enumerable set of primes, there is a single instance of rate four that attains its rate over exactly those prime alphabet sizes, and \citet{Nunley} obtains the same conclusion at rate three. For single instances whose optimal linear rate is the same over every field, \citet{GanzWidths} characterizes which functions of the characteristic alone can arise as the greatest common divisor of the attaining widths. In these results the alphabet varies while the instance is fixed. In \cref{thm:main} the alphabets are fixed as well, and only the ratio varies.

\paragraph{Computation by tilings.}
\citet{Kari} constructs an aperiodic set of tiles in which a row represents a real number and vertical steps multiply this number by rational factors. \citet{KariUndecidable} represents affine maps in the same way to simulate Turing machines. We use the same representation. In our setting the represented number is the frequency of a type of tile, which we need to control, and the argument has to apply to operators as well as to tilings.

\section{Model}\label{sec:model}

\paragraph{Codes and schedules.}
We call an independent set of a strong product a \emph{code}, its elements \emph{words}, and the coordinates of the product \emph{sites}. We say that graphs $G,H$ and an integer $K$ satisfy the \emph{capacity identity} if
\begin{equation}\label{eq:identity}
\Theta(\prodgraph{a}{b})=K^{a+b}\qquad\text{for all }a,b\in\N_0.
\end{equation}
The \emph{fraction} of a nonzero pair $(a,b)\in\N_0^2$ is $a/(a+b)$. A fraction is \emph{attained} if it is the fraction of some nonzero attaining schedule. Let $a,b$ be positive integers. Under the capacity identity, $\prodgraph{a}{b}$ attains its capacity if and only if the fraction $a/(a+b)$ is attained. The forward direction is immediate. Conversely, if an attaining schedule $(a',b')$ has the same fraction as $(a,b)$, then $(a',b')=i(a_0,b_0)$ and $(a,b)=j(a_0,b_0)$ for some positive integers $i,j$ and some $(a_0,b_0)\in\N_0^2$. Since $\cS(G,H)$ is closed under addition, it contains $j(a',b')=i(a,b)$.

\paragraph{Tile systems.}
A \emph{tile system} consists of a finite set $\cT$ of tiles, a function $f:\cT\to\{0,1\}$, and a set of \emph{allowed} triples in $\cT^3$. We call $f(\tau)$ the \emph{type} of the tile $\tau$. Tiles of type $1$ will correspond to uses of $G$, and tiles of type $0$ to uses of $H$. A triple lists a central tile, its right neighbor and its upper neighbor, in this order. A \emph{periodic tiling} assigns a tile to every site of a finite torus $\Z/n_1\Z\times\Z/n_2\Z$ such that the triple at every site is allowed.

\paragraph{Operator representations.}
We also use a finite-dimensional operator version of the same rules. An \emph{operator representation} of a tile system consists of a nonzero finite-dimensional complex Hilbert space $\cH$, two commuting unitary operators $U,V$ on $\cH$, and mutually orthogonal projections $(P_\tau)_{\tau\in\cT}$ that sum to the identity. We require that the three families $(P_\tau)$, $(UP_\tau U^*)$ and $(VP_\tau V^*)$ commute with one another, and that $P_{\tau_1}\cdot UP_{\tau_2}U^*\cdot VP_{\tau_3}V^*=0$ for every triple $(\tau_1,\tau_2,\tau_3)$ that is not allowed. For a function $z:\cT\to\R$, write $Z(z)=\sum_{\tau\in\cT}z(\tau)P_\tau$. The three families have a common orthonormal eigenbasis, and each basis vector has an allowed triple of labels. Thus every equality or inequality that holds pointwise on allowed triples also holds for the corresponding operators, where the operators $Z(z)$, $UZ(z)U^*$ and $VZ(z)V^*$ give the values of $z$ at the central tile, the right neighbor and the upper neighbor, respectively. For instance, if the rules require $z$ to be unchanged horizontally, then $UZ(z)U^*=Z(z)$. The \emph{fraction} of an operator representation is $\tr Z(f)/\dim\cH$.

Every periodic tiling gives an operator representation with the same fraction, in which $\cH$ has one basis vector for each site and $U,V$ are translations. The converse need not hold.

\section{From Ratios to Tiles}\label{sec:reduce}

We first define $\rho$ and the sequence of fractions that approaches it. We then state the connection between tile systems and graphs that reduces \cref{thm:main} to the design of a tile system.

\subsection{A sequence of attained fractions}\label{sec:digits}

Fix an effective enumeration of all pairs of a Turing machine and an input, indexed by $1,2,\ldots$, and say that index $i$ halts if the $i$th machine halts on the $i$th input. For $s\ge 1$, let $w_s$ be the word of length $s$ over $\{2,6\}$ whose $i$th digit is $6$ if index $i$ halts within $s$ steps, and $2$ otherwise. Let $\cL$ consist of the empty word and the words $w_s$ for all $s\ge 1$. Membership in $\cL$ is decidable, since a nonempty word of length $s$ belongs to $\cL$ if and only if it equals $w_s$. For a word $c_1\cdots c_j$ over $\{2,6\}$, let $y(c_1\cdots c_j)=\sum_{i=1}^jc_i8^{-i}$, so that the empty word has value $0$. The numbers $y(w_s)$ are strictly increasing in $s$, since existing digits can only increase and a positive digit is appended. Their limit is
\begin{equation}\label{eq:rho}
\rho=\sum_{i=1}^{\infty}c_i^*8^{-i},\qquad\text{where }c_i^*=6\text{ if index }i\text{ halts, and }c_i^*=2\text{ otherwise}.
\end{equation}
In particular, $y(w)<\rho$ for every $w\in\cL$, and $0<\rho\le\sum_{i\ge 1}6\cdot 8^{-i}=6/7$.

Approximations to $\rho$ of arbitrary precision decide the halting problem. Indeed, suppose that we know the first $i-1$ digits. Subtracting their contribution from $\rho$ and multiplying by $8^i$ leaves a number in $[c_i^*,c_i^*+6/7]$. An approximation to this number with error less than $1/2$ determines whether $c_i^*$ is $2$ or $6$. Since the halting problem is undecidable~\citep{Turing}, $\rho$ is not computable.

\subsection{From tilings to graphs}\label{sec:interface}

\begin{lemma}\label{lem:interface}
Given a tile system in which each of the two types occurs in some periodic tiling, one can effectively construct connected graphs $G,H$ and an integer $K\ge 2$ that satisfy the capacity identity~\eqref{eq:identity} and the following two properties for all $a,b\in\N_0$ with $a+b>0$.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item If there is a periodic tiling with $a$ sites of type $1$ and $b$ sites of type $0$, then $(a,b)\in\cS(G,H)$.
\item If $(a,b)\in\cS(G,H)$, then there is an operator representation of fraction $a/(a+b)$.
\end{enumerate}
\end{lemma}

We prove \cref{lem:interface} in \cref{sec:graphs,sec:markers,sec:capacity}. Both types are required to occur so that neither graph is empty. The second property gives less than a periodic tiling. In \cref{sec:machine} we therefore design a tile system for which the upper bound on the fraction holds for all operator representations.

\section{Reading a Computation from a Frequency}\label{sec:machine}

In this section we construct the tile system and prove \cref{thm:main} assuming \cref{lem:interface}. A row of a tiling represents a configuration of a program, and moving up one row executes one instruction. Following \citet{Kari,KariUndecidable}, the horizontal average of a sequence of bits represents a number in $[0,1]$.

\subsection{The program}\label{sec:program}

We use a finite program with finitely many registers holding nonnegative integers~\citep{Minsky}. An instruction can change the state, increment a register, or test whether a register is zero and decrement it if it is positive. The program has two special states, $\readstate$ and $\halt$. It starts in $\readstate$ with all registers equal to zero. The state $\readstate$ has three branches. On each of the two \emph{digit branches}, the program reads a digit $c\in\{2,6\}$, stores it, and returns to $\readstate$. On the \emph{end-of-input branch}, it checks whether the word that it has stored belongs to $\cL$. If so, it enters $\halt$, and otherwise it runs forever. From $\halt$ it returns to $\readstate$ with all registers reset to zero.

Such a program exists because $\cL$ is decidable and register machines simulate Turing machines~\citep{Minsky}. For concreteness, a stack can be stored as an integer in a fixed base, with nonzero digits for the symbols and the top symbol as the least significant digit. Pushing a symbol multiplies the integer by the base and adds a digit, and popping a symbol divides by the base with remainder. Both operations move units between the register and a scratch register, with the remainder kept in the state. Two such stacks simulate the tape of a Turing machine.

\subsection{The tile system}\label{sec:rules}

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
Data on a tile & Values & Purpose\\
\midrule
type $f$ & $\{0,1\}$ & channel used at the site\\
control label & states with a choice of branch & current instruction\\
register bit $z$, carry $h_z$ & $\{0,1\}$, $\frac12\Z\cap[-1,2]$ & average $2^{-m}$ for a register of value $m$\\
input bit $z_*$, carry $h_*$ & $\{0,1\}$, $\Z\cap[-1,8]$ & average encodes the unread input\\
auxiliary digit $d$, carry $h_d$ & $\{1,\ldots,6\}$, $\frac13\Z\cap[-1,2]$ & forces the program to halt\\
multiplier $\mu$ & $\{2,1/3\}$ & factor applied to the average of $d$\\
\bottomrule
\end{tabular}
\caption{The data on a tile. There is one register bit and one carry for each register.}\label{tab:tile}
\end{table}

\Cref{tab:tile} lists the data on a tile. For a datum $z$ of the central tile, we write $z_{\rt}$ and $z_{\up}$ for its value at the right and upper neighbors, respectively. A triple is allowed if it satisfies all of the following rules.

\paragraph{Control.}
The control label is unchanged horizontally. It consists of the current state and, if the instruction at this state has several branches, a choice of branch. The state of the upper neighbor must be the successor prescribed by the label. The type $f$ is unchanged vertically.

\paragraph{Registers.}
At every state other than $\halt$, each register bit satisfies
\begin{equation}\label{eq:reg}
z_{\up}=\lambda z+(h_z)_{\rt}-h_z,\qquad
\lambda=\begin{cases}
1/2 & \text{if the register is incremented},\\
2 & \text{if the register is decremented},\\
1 & \text{otherwise}.
\end{cases}
\end{equation}
When the instruction tests this register, the zero branch requires $z=1$, and the positive branch requires $z+z_{\rt}\le 1$. At $\halt$ we require $z_{\up}=1$ instead of~\eqref{eq:reg}.

\paragraph{Input.}
At $\halt$ we require $(z_*)_{\up}=f$, which loads the frequency of type $1$ into the computation. On the digit branch for $c\in\{2,6\}$ we require
\begin{equation}\label{eq:parse}
(z_*)_{\up}=8z_*-c+(h_*)_{\rt}-h_*.
\end{equation}
On all other labels we require $(z_*)_{\up}=z_*$, and on the end-of-input branch we also require $z_*=0$. If the input bits have average $y$, then reading the digit $c$ changes the average to $8y-c$, which removes the leading base-eight digit.

\paragraph{Forcing the program to halt.}
The preceding rules describe the computation after a visit to $\halt$. We must also exclude computations that never visit $\halt$. For this we adapt the row multipliers of \citet{Kari}. The multiplier $\mu$ is unchanged horizontally, and at every state other than $\halt$ we require
\begin{equation}\label{eq:reset}
d_{\up}=\mu d+(h_d)_{\rt}-h_d.
\end{equation}
There is no constraint on $d_{\up}$ at $\halt$. If a periodic tiling had no row in the state $\halt$, then the positive average of the auxiliary digit would return to itself after multiplication by a nonempty product of factors $2$ and $1/3$, which is impossible. In \cref{lem:eigen} we make the same argument for operator representations by using a determinant.

These rules involve finitely many tiles and specify a finite set of allowed triples, so they define a tile system.

\subsection{Accepted words give periodic tilings}\label{sec:torus}

\begin{lemma}\label{lem:torus}
For every $w\in\cL$ there is a periodic tiling of fraction $y(w)$ for the tile system of \cref{sec:rules}.
\end{lemma}

\begin{proof}
Run the program on $w$ from the initial configuration until it first enters $\halt$. Use one row for each configuration, including the last one, and place the first row above the last. The control label of each row is given by this run.

For a nonnegative rational number $x$ and $i\in\Z$, let $b_i(x)=\lfloor(i+1)x\rfloor-\lfloor ix\rfloor$. This sequence is periodic with average $x$ over a period, and it consists of bits if $x\le 1$. Suppose that a row has entries $b_i(x)$, and that the next row should have average $x'=\lambda x-c$ for an integer $c$. Let
\begin{equation}\label{eq:carry}
h_i=\lfloor ix'\rfloor-\lambda\lfloor ix\rfloor+ic=\lambda\{ix\}-\{ix'\},
\end{equation}
where $\{\cdot\}$ denotes the fractional part. Then $b_i(x')=\lambda b_i(x)-c+h_{i+1}-h_i$ for every $i$.

In every row, let the type at position $i$ be $b_i(y(w))$. The input bits in a row are given by the same formula, applied to the value of the unread suffix of $w$, which starts at $y(w)$ and ends at $0$. On a digit branch, use~\eqref{eq:carry} with $\lambda=8$ and with $c$ equal to the digit. This gives an integral carry in $[-1,8]$. On all other rows use zero input carries. The input bits in the first row agree with the types, so the rule at $\halt$ holds.

For a register of value $m$, use the bits $b_i(2^{-m})$. At states other than $\halt$, use~\eqref{eq:carry} with $c=0$ and the multiplier $\lambda$ of~\eqref{eq:reg}. The carry belongs to $\frac12\Z\cap[-1,2]$. A register of value zero has all bits equal to one. If $m>0$, then two consecutive bits sum to at most one, because $2\cdot 2^{-m}\le 1$. Hence the rules for both branches of a test hold. All registers are zero in the first row, so the rule at $\halt$ holds.

For the auxiliary digit, start with average $x=6$ in the first row. In every row before the last, move to $x'=2x$ with $\mu=2$ if $x\le 3$, and to $x'=x/3$ with $\mu=1/3$ otherwise. All of these averages belong to $[1,6]$. Use the digits $b_i(x)$ and the carries~\eqref{eq:carry} with $c=0$ and $\lambda=\mu$, which belong to $\frac13\Z\cap[-1,2]$. The last row is in the state $\halt$ and permits a return to average $6$. In that row, set $\mu=2$, and set all unused carries to zero.

All of these averages are rational. A common multiple of their denominators is a horizontal period of all bits, digits and carries, and we use it as the width of the torus.
\end{proof}

\subsection{Eigenvalues give accepted words}\label{sec:operator}

Consider an operator representation of the tile system of \cref{sec:rules}. For an operator $A$ on $\cH$, let
\begin{equation}\label{eq:average}
\av A=\lim_{t\to\infty}\frac1t\sum_{i=0}^{t-1}U^iA(U^*)^i.
\end{equation}
This limit exists. In an eigenbasis of $U$, the entries of $A$ between different eigenvalues are multiplied by averages of geometric sequences whose ratio has modulus one and differs from one. These averages tend to zero. All other entries are unchanged. Averaging preserves the trace, the identity and the positive semidefinite order. It satisfies $\av{UAU^*-A}=0$, and $\av A$ commutes with $U$. Since $U$ and $V$ commute, $\av{VAV^*}=V\av AV^*$. If an operator $A'$ commutes with $U$, then $\av{AA'}=\av AA'$ and $\av{A'A}=A'\av A$.

Let $Y=\av{Z(f)}$. By definition, $\tr Y=\tr Z(f)$.

\begin{lemma}\label{lem:eigen}
In every operator representation of the tile system of \cref{sec:rules}, each eigenvalue of $Y$ equals $y(w)$ for some $w\in\cL$.
\end{lemma}

\begin{proof}
Let $Z_j$, $Z_*$, $Z_d$ and $Z_\mu$ be the operators $Z(z)$ in which $z$ is the bit of the $j$th register, the input bit, the auxiliary digit and the multiplier, respectively. A \emph{control projection} is a sum of the projections $P_\tau$ over all tiles $\tau$ whose control label belongs to a given set. Control projections and $Z_\mu$ commute with $U$, because the control label and the multiplier are unchanged horizontally. They also commute with $Z(f)$, and hence with $Y$. Since $f$ is unchanged vertically, $VZ(f)V^*=Z(f)$, so $Y$ commutes with $V$.

\paragraph{Finding a vector in the halting state.}
Let $E_\halt$ be the control projection for the state $\halt$. Let $y$ be an eigenvalue of $Y$, let $\cE$ be its eigenspace, and let $\Pi_y$ be the orthogonal projection onto $\cE$. We claim that $\cE$ contains a unit vector in the range of $E_\halt$. Suppose not. Since $E_\halt$ commutes with $\Pi_y$, the operator $I-E_\halt$ is the identity on $\cE$. We multiply the operator form of~\eqref{eq:reset} on the right by $I-E_\halt$ and average. The difference of carries vanishes, which gives $(V\av{Z_d}V^*)(I-E_\halt)=Z_\mu\av{Z_d}(I-E_\halt)$. The operators $V$ and $Z_\mu$ preserve $\cE$ and its orthogonal complement. Let $S$ be the restriction of $\Pi_y\av{Z_d}\Pi_y$ to $\cE$. Then $V|_{\cE}\,S\,(V|_{\cE})^*=Z_\mu|_{\cE}\,S$. Since $d\ge 1$, we have $S\succeq I$, and hence $\det S\ne 0$. Taking determinants gives $1=\det(Z_\mu|_{\cE})=2^i3^{-j}$, where $i$ and $j$ are the multiplicities of the eigenvalues $2$ and $1/3$ of $Z_\mu|_{\cE}$. Unique factorization gives $i=j=0$, which contradicts $\dim\cE=i+j>0$. Let $\xi$ be a unit vector in $\cE$ in the range of $E_\halt$.

\paragraph{Following its orbit.}
Let $E$ be the control projection for a label, and let $E'$ be the control projection for its successor state, including all branches of that state. The control rule gives $E\preceq VE'V^*$, so $V^*$ maps the range of $E$ into the range of $E'$. Let $T_j=\av{Z_j}$ and $T_*=\av{Z_*}$. These operators satisfy $0\preceq T_j\preceq I$ and $0\preceq T_*\preceq I$, and they commute with all control projections. The argument does not require them to commute with one another.

Averaging the rules at $\halt$ gives $(VT_jV^*)E_\halt=E_\halt$ and $(VT_*V^*)E_\halt=YE_\halt$. Hence $V^*\xi$ is in the state $\readstate$, it is an eigenvector of every $T_j$ with eigenvalue $1$, and it is an eigenvector of $T_*$ with eigenvalue $y$. This represents the initial configuration with input $y$.

Let $E$ be the control projection for a label whose state is not $\halt$. By~\eqref{eq:reg}, $(VT_jV^*)E=\lambda T_jE$. Hence, if a vector $\eta$ in the range of $E$ satisfies $T_j\eta=2^{-m}\eta$, then $T_jV^*\eta=\lambda 2^{-m}V^*\eta$, which is the eigenvalue that represents the updated register. When the instruction tests the $j$th register, averaging the rules for the two branches shows that $T_j$ is the identity on the range of the control projection for the zero branch, and is at most $I/2$ on that for the positive branch. Since $T_j$ commutes with both projections, a vector in this state with eigenvalue $2^{-m}$ belongs to the zero branch if $m=0$, and to the positive branch if $m>0$.

If $E$ is the control projection for the digit branch of $c$, then~\eqref{eq:parse} gives $(VT_*V^*)E=(8T_*-cI)E$. Since $0\preceq VT_*V^*\preceq I$, the spectrum of $T_*$ on the range of $E$ lies in $[c/8,(c+1)/8]$. On the end-of-input branch, $T_*$ is zero. The sets $\{0\}$, $[2/8,3/8]$ and $[6/8,7/8]$ are disjoint, so an eigenvector of $T_*$ in the state $\readstate$ belongs to exactly one branch. If its eigenvalue is $x$ and it belongs to the digit branch of $c$, then its image under $V^*$ has eigenvalue $8x-c$. On every other label whose state is not $\halt$, the eigenvalue of $T_*$ is unchanged.

By induction, the vectors $(V^*)^i\xi$ for $i\ge 1$ follow a single execution of the program until it enters $\halt$, and each of them is an eigenvector of $T_*$ and of every $T_j$. This execution must enter $\halt$. Otherwise, $(V^*)^i\xi$ is orthogonal to $\xi$ for every $i\ge 1$. Since $V$ is unitary, the vectors $(V^*)^i\xi$ for $i\ge 0$ are then mutually orthogonal, which is impossible in finite dimension.

The execution can enter $\halt$ only by taking the end-of-input branch with input eigenvalue $0$ and accepting the stored word $w\in\cL$. Undoing the digit branches gives $y=y(w)$.
\end{proof}

\begin{lemma}\label{lem:freq}
Every operator representation of the tile system of \cref{sec:rules} has fraction strictly smaller than $\rho$.
\end{lemma}

\begin{proof}
The fraction is $\tr Z(f)/\dim\cH=\tr Y/\dim\cH$, which is the average of the eigenvalues of $Y$, counted with multiplicity. By \cref{lem:eigen}, each eigenvalue equals $y(w)$ for some $w\in\cL$, and $y(w)<\rho$.
\end{proof}

\subsection{Proof of the main result}\label{sec:finish}

\begin{proof}[Proof of \cref{thm:main}, assuming \cref{lem:interface}]
The word $w_1\in\cL$ has $0<y(w_1)<1$, so \cref{lem:torus} gives a periodic tiling in which both types occur. Let $G,H,K$ be given by \cref{lem:interface} for the tile system of \cref{sec:rules}. We claim that the set of attained fractions is $\Q\cap[0,\rho)$.

By \cref{lem:interface}(ii) and \cref{lem:freq}, every attained fraction is a rational number smaller than $\rho$. Conversely, \cref{lem:interface}(i) and \cref{lem:torus} show that $0$ and $y(w_s)$ are attained for every $s\ge 1$. Let $r\in\Q$ with $0<r<\rho$, and choose $s$ with $r<y(w_s)$. Let $(0,b_0)$ and $(a_1,b_1)$ be nonzero attaining schedules of fractions $0$ and $y(w_s)$. For all nonnegative integers $i,j$ with $j>0$, the pair $i(0,b_0)+j(a_1,b_1)$ is an attaining schedule of fraction $ja_1/(ib_0+j(a_1+b_1))$. This fraction equals $r$ when $i/j=(a_1/r-(a_1+b_1))/b_0$, which is a positive rational number because $r<a_1/(a_1+b_1)$. This proves the claim.

As observed in \cref{sec:model}, for positive integers $a,b$ the graph $\prodgraph{a}{b}$ attains its capacity if and only if the fraction $a/(a+b)$ is attained, which by the claim is equivalent to $a/(a+b)<\rho$. An oracle for this problem therefore compares any rational number in $(0,1)$ with $\rho$. Binary search then gives approximations to $\rho$ of arbitrary precision, which decide the halting problem by \cref{sec:digits}. Conversely, given $a,b$, consider the program that enumerates $k=1,2,\ldots$, computes $\alpha(\prodgraph{ka}{kb})$ by exhaustive search, and halts when this number equals $K^{k(a+b)}$. An oracle for the halting problem decides whether this program halts.
\end{proof}

\section{Encoding Local Rules by Two Graphs}\label{sec:graphs}

It remains to prove \cref{lem:interface}. Fix a tile system in which each of the two types occurs in some periodic tiling. We construct two intermediate graphs $X_1$ and $X_0$, one for each type, and an integer $Q$ such that every code on $n$ sites has size at most $Q^n$. Here and below, a product on $n$ sites uses a graph $X_1$ or $X_0$ of prescribed type at each site. We call a code of size $Q^n$ a \emph{full code}. In this section we show that a periodic tiling gives a full code. In \cref{sec:markers} we show that a full code gives an operator representation. In \cref{sec:capacity} we modify the graphs so that the upper bound becomes the capacity, without changing which schedules admit full codes.

The construction is an adaptation of that of \citet{Goel}, from which we take the matrices, the ports and the comparisons of tags. We make three changes. First, the displayed data are indexed by displacements in $\Z^2$. Second, these data include tiles. Third, two conditions in the real test below, which concern the equality of patches, are new. They force the tiles at three neighboring sites to agree across words, which is what lets us transport the tiles in \cref{sec:transport}.

The construction uses five tests of confusability. Two of them bound the size of a code. Two more force every word of a full code to match its outgoing data with its incoming data, which lets us follow a marker placed at a single site. The last test compares markers across different words, and its real matrices turn agreement in these comparisons into equalities between projections.

\subsection{Fitting matrices}\label{sec:fitting}

A \emph{fitting matrix} of a graph over a field has rows and columns indexed by the vertices, has all diagonal entries equal to one, and vanishes at every pair of distinct nonadjacent vertices. The \emph{fitting rank} of the graph over the field is the minimum rank of such a matrix. On an independent set, the corresponding submatrix is the identity, so the fitting rank is an upper bound on the independence number~\citep{Haemers}. The tensor product of fitting matrices over the same field is a fitting matrix of the strong product, and its rank is the product of their ranks.

Let $\mathcal F=\{\F_{41},\F_{53},\F_{71},\F_{83},\R\}$ and $[R]=\{1,\ldots,R\}$. We use the following matrices of \citet{Goel}.

\begin{lemma}\label{lem:ports}
For every finite nonempty set $\mathcal Z$, one can effectively construct an integer $R\ge 1$ and, for each $\mathbb K\in\mathcal F$, two symmetric matrices $O_{\mathbb K},I_{\mathbb K}$ over $\mathbb K$ indexed by $\mathcal Z\times[R]$, with the following properties.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item All diagonal entries of both matrices are equal to one, and $\rank O_{\mathbb K}\cdot\rank I_{\mathbb K}\le R$. The real matrices are positive semidefinite and have rational entries.
\item Suppose that the entries of $O_{\mathbb K}$ and $I_{\mathbb K'}$ at the pair $(z,r),(z',r')$ are both nonzero. If $\mathbb K\ne\mathbb K'$, then $(z,r)=(z',r')$. If $\mathbb K=\mathbb K'$ and $z=z'$, then $r=r'$.
\end{enumerate}
\end{lemma}

The two matrices are used at the outgoing and incoming ends of a directed edge. We say that a pair of indices \emph{passes the comparison} if the corresponding matrix entry is nonzero. Two words may be confusable for different reasons at the two ends of an edge. In that case, the second property forces them to agree in the entire index on this edge.

\subsection{Vertices}\label{sec:vertices}

Let $e_1=(1,0)$ and $e_2=(0,1)$. For $j\ge 0$ let $W_j=\{w\in\Z^2:\|w\|_1\le j\}$. Let $W=W_2$ and $\cI=\{(u,v)\in W\times W:v-u\in W\}$. We call a vertex of $X_1$ or $X_0$ a \emph{letter}. It consists of the following data.

\begin{itemize}
\item \emph{Tiles and tags.} At each displacement in $W_3$, the letter displays a tile and a \emph{tag}. A tag has two \emph{slots}, called $B$ and $C$, and each slot holds a symbol in $\{\blank,L\}\cup\cA$. Here $\blank$ denotes a blank, and $\cA$ is a cyclic group of prime order greater than $2|W|+2|\cI|+3$ that contains neither $\blank$ nor $L$. The \emph{central} tile and tag are those at displacement zero.
\item \emph{Patch.} The triple of tiles displayed at $0,e_1,e_2$ must be allowed. We call it the \emph{patch} of the letter.
\item \emph{Ports.} The letter has an outgoing port and an incoming port in each direction $g\in\{e_1,e_2\}$. For $v\in\{0,\pm e_1,\pm e_2\}$, the \emph{array} at $v$ consists of the tiles and tags displayed at $v+w$ for all $w\in W$. The \emph{record} of the outgoing port in direction $g$ is the ordered pair of arrays at $0$ and $g$, and the record of the incoming port is the ordered pair of arrays at $-g$ and $0$. Each port also stores two symbols $\sigma$ and $r$, described below.
\end{itemize}

The letter belongs to $X_1$ if its central tile has type $1$, and to $X_0$ otherwise. All other parameters of the construction are common to the two graphs. Both graphs are nonempty, because both types occur in periodic tilings.

We reserve distinct elements $D$ and $a_{uv},b_{uv}$ of $\cA$ for all $(u,v)\in\cI$. We also label each unordered pair of distinct elements of $\cA$ by a displacement in $W$, such that for each displacement the pairs with this label form a connected graph on $\cA$. To do so, reserve a different nonzero difference, up to sign, for each displacement. The pairs with a given difference form a spanning cycle, because the order of $\cA$ is prime. Assign the label zero to all remaining pairs.

We assign a distinct prime $p_{g,o}$ to every pair of a direction $g$ and a possible record $o$ of an outgoing or incoming port in this direction, and let $M_g=\prod_op_{g,o}$. The symbol $\sigma$ at a port in direction $g$ belongs to $[M_g]$. For each record $o$, fix a bijection between $[M_g]$ and $[p_{g,o}]\times[M_g/p_{g,o}]$, which splits $\sigma$ into two components. Apply \cref{lem:ports} with $\mathcal Z$ equal to the set of all possible triples $(g,o,\sigma)$. The symbol $r$ at a port belongs to $[R]$, and the matrix index of the port is $((g,o,\sigma),r)$. The choices of $(\sigma,r)$ at the four ports of a letter are unrestricted. Finally, let
\begin{equation}\label{eq:Q}
N=(|\cA|+2)^2,\qquad Q_0=R^2M_{e_1}M_{e_2},\qquad Q=NQ_0.
\end{equation}
Here $N$ is the number of tags. In a full code, each site will contribute one tag and one pair $(\sigma,r)$ for each of its two outgoing ports.

\subsection{Edges}\label{sec:edges}

Two distinct letters are adjacent if at least one of the following five tests passes. The test over $\mathbb K\in\mathcal F$ requires that the comparisons pass at all four pairs of corresponding ports of the two letters, using $O_{\mathbb K}$ for outgoing ports and $I_{\mathbb K}$ for incoming ports. It also imposes the following requirements.
\begin{itemize}
\item For $\F_{41}$ and $\F_{83}$, the central tags and both outgoing symbols $\sigma$ must agree.
\item For $\F_{53}$, the central tags must agree. In addition, at every port where the two records agree, the symbols $\sigma$ must agree in the first component if the port is outgoing, and in the second component if it is incoming. For $\F_{71}$, the two components are interchanged.
\item For $\R$, both outgoing symbols $\sigma$ must agree, and none of the detections defined next may occur.
\end{itemize}

Two letters have a \emph{change} at a slot and a displacement if they display different symbols there. The change is \emph{central} if the displacement is zero. In the following rules, a change is central unless a displacement is specified. In a change between a blank and a nonblank symbol, the \emph{nonblank side} is the letter that displays the nonblank symbol.
\begin{enumerate}[label=\textnormal{(\arabic*)},ref=\arabic*]
\item\label{rule:group} For each $w\in W$, detect a change in either slot at $w$ between two elements of $\cA$ whose pair has label $w$. For $w=0$, this detection also requires that the two patches agree.
\item\label{rule:pair} For each $(u,v)\in\cI$, let $s=v-u$. Detect a change between $\blank$ and $a_{uv}$ in $B$, unless there is a change between $\blank$ and $b_{uv}$ in $C$ at $s$ with the opposite nonblank side. Symmetrically, detect a change between $\blank$ and $b_{uv}$ in $C$, unless there is a change between $\blank$ and $a_{uv}$ in $B$ at $-s$ with the opposite nonblank side. There is also a \emph{joint detection}, which requires a change between $\blank$ and $a_{uv}$ in $B$ at $u$ and a change between $\blank$ and $b_{uv}$ in $C$ at $v$, with opposite nonblank sides and with equal patches.
\item\label{rule:double} Detect a change between $\blank$ and $L$ in either slot, unless there is a change between $\blank$ and $D$ in the other slot at some displacement in $W$. Detect a change between $D$ and $L$ in either slot, unless there is a change between a blank and a nonblank symbol in the other slot at some displacement in $W$.
\item\label{rule:remaining} Detect every other kind of central change, including a change between $\blank$ and $D$. This rule does not apply to changes between two elements of $\cA$ or to the kinds of central changes in rules~\ref{rule:pair} and~\ref{rule:double}, even when the conditions for detection in those rules fail.
\end{enumerate}

The two requirements on patches, in rules~\ref{rule:group} and~\ref{rule:pair}, are our additions to the detections of \citet{Goel}. They make some pairs of letters harder to distinguish, and thereby force the patches to be consistent across the words of a full code. All tests are symmetric, every letter passes every test when compared with itself, and the outcomes are computable.

For $\F_{41}$ and for $\F_{83}$, consider the matrix whose entry at two letters is the product of the four entries of the port matrices and the indicators that the central tags and the outgoing symbols $\sigma$ agree. Its restriction to the letters of $X_1$ or of $X_0$ is a fitting matrix of that graph. It is obtained from a tensor product by selecting rows and columns, possibly with repetitions. Its rank is at most $R^2NM_{e_1}M_{e_2}=Q$, and at most $Q_0$ when the central tag is fixed. In particular, $Q^n$ is an upper bound on the size of every code on $n$ sites.

\subsection{A periodic tiling gives a full code}\label{sec:honest}

Fix a periodic tiling with $n$ sites. Choose a tag independently at each site, and a pair $(\sigma,r)$ independently on every directed step to the right or up. At each site and displacement, display the tile and tag found there on the torus. Copy the pair on each step to the ports at both of its ends. The records of these two ports coincide by construction. By~\eqref{eq:Q}, these choices give $Q^n$ distinct words. We show that they form a code.

Suppose that two of these words are equal or adjacent in every coordinate. At each site, choose a test that passes. If the tests at the two ends of a step use different fields, then \cref{lem:ports} forces the two words to agree in the entire record and in both symbols on this step. Consider a site at which the central tags differ. On every path of length at most two from this site, the same field is used throughout. Indeed, at the first step where the field changes, the record would contain the tag of the original site, on which the two words differ. The field must be $\R$, since the other tests require equal central tags.

We now exclude every kind of central change. By rule~\ref{rule:remaining}, there is no change between $\blank$ and $D$. A change between $\blank$ and $a_{uv}$ in $B$ forces a change between $\blank$ and $b_{uv}$ in $C$ at $s=v-u$ with the opposite nonblank side, by rule~\ref{rule:pair}. Moving by $-u$ leads to a site where the real test is used and the joint detection of rule~\ref{rule:pair} occurs, since both words display the same tiling and hence the same patches. A change between $\blank$ and $b_{uv}$ in $C$ is excluded in the same way by moving by $-v$. A change between $\blank$ and $L$ would require a change between $\blank$ and $D$ in the other slot at some displacement in $W$. This would be a central change at the corresponding site, which we have excluded. Thus no slot changes between a blank and a nonblank symbol, and rule~\ref{rule:double} excludes changes between $D$ and $L$. For a change between two elements of $\cA$ whose pair has label $w$, moving by $-w$ leads to a detection by rule~\ref{rule:group}. By rule~\ref{rule:remaining}, no other kind of change is possible.

Hence all tags agree, and so do all records. On a step where the same field is used at both ends, the additional requirements of the tests at the two ends together force the entire symbol $\sigma$ to agree, and \cref{lem:ports} then forces $r$ to agree. We have already treated steps with different fields. Thus the two words are identical, and the code is full.

\section{Recovering an Operator Representation}\label{sec:markers}

Fix a full code $\cC$ on $n$ sites, of which $a$ have type $1$ and $b$ have type $0$. We show that $\cC$ gives an operator representation of fraction $a/n$. The data displayed in each word can be read by following two permutations of the sites. These permutations may depend on the word, and we do not know that they commute. We use changes of orthonormal bases to obtain commuting unitary operators that retain the local rules. Up to and including the construction of these operators, the argument follows \citet{Goel}. The comparisons of patches and the transport of tiles in \cref{sec:transport} are new.

\subsection{Matching the ports of each word}\label{sec:matching}

For $X\in\cC$, let $m_{g,o}(X)$ be the number of outgoing ports in direction $g$ with record $o$, minus the number of incoming ports in direction $g$ with record $o$. Let $\eta(X)=\prod_{g,o}p_{g,o}^{m_{g,o}(X)}$. We claim that
\begin{equation}\label{eq:balance}
\sum_{X\in\cC}\frac{1}{\eta(X)}\le Q^n\qquad\text{and}\qquad\sum_{X\in\cC}\eta(X)\le Q^n.
\end{equation}

Fix the array of all central tags. For each site, port and possible record, independently guess a uniformly random value for the component of $\sigma$ that is tested over $\F_{53}$. Retain a word if the guesses are correct at its actual records. The product of the numbers of possible values of the guesses used by $X$ is $(M_{e_1}M_{e_2})^n\eta(X)$, since an outgoing port contributes $p_{g,o}$ and an incoming port contributes $M_g/p_{g,o}$. Any two retained words satisfy all additional requirements of the test over $\F_{53}$. Distinct words of the code must fail this test at some site. Hence, on the retained words, the tensor product of the port matrices alone restricts to the identity. Its rank is at most $R^{2n}$, so at most $R^{2n}$ words are retained. Taking expectations gives $\sum_X1/\eta(X)\le(R^2M_{e_1}M_{e_2})^n=Q_0^n$, where the sum is over the words with the given central tags. Summing over the $N^n$ arrays of central tags proves the first inequality in~\eqref{eq:balance}. Using $\F_{71}$ in the same way reverses the exponents and gives the second.

Since $|\cC|=Q^n$, and $x+x^{-1}\ge 2$ for all $x>0$ with equality only at $x=1$, we have $\eta(X)=1$ for every $X\in\cC$. Unique factorization gives $m_{g,o}(X)=0$ for all $g$ and $o$. Within each word, match the outgoing ports with each record to the incoming ports with the same record, arbitrarily. This gives a permutation of the sites for each direction $g\in\{e_1,e_2\}$. For the direction $-g$, use the inverse permutation.

Consider a step from site $i$ to site $j$ in direction $g$. Since the two records are equal, for every $w\in W$ the data at displacement $g+w$ from $i$ equal the data at $w$ from $j$, and the data at $-g+w$ from $j$ equal the data at $w$ from $i$. Iterating, the tile and tag displayed at $w\in W$ from $i$ are the central data of the site reached from $i$ by following any shortest path for $w$. For each pair $w,-w$, fix two such paths that are reverses of one another with inverted steps. Each path acts on the sites by a permutation. In particular, if a symbol occurs in a given slot of the central tag of exactly one site, then for each $w\in W$ it occurs in this slot at displacement $w$ from exactly one site.

\subsection{Bases indexed by markers}\label{sec:bases}

The real matrices of \cref{lem:ports} are positive semidefinite with unit diagonal, so they are Gram matrices of unit vectors. For a word $X$, let $\psi_X$ be the tensor product of the unit vectors of all its port indices, using $O_{\R}$ for outgoing ports and $I_{\R}$ for incoming ports. By the bound on the ranks, all these vectors lie in a common space of dimension at most $R^{2n}$. We embed it in a complex Hilbert space $\cH_0$ of dimension $\ell=R^{2n}$. Fix the values of all outgoing symbols $\sigma$ at all sites, which we call a \emph{setting}. If two distinct words with the same setting have nonorthogonal vectors, then a detection occurs at some site, since otherwise they would pass the real test at every site.

We consider the following arrays of central tags, in which all unspecified slots are blank.
\begin{itemize}
\item A \emph{single marker} places one element of $\cA$ in slot $B$ or $C$ at one site.
\item A \emph{double marker} places a symbol in $B$ at a site $x$ and a symbol in $C$ at a site $y$, where $x=y$ is allowed. The ordered pair of symbols is $(D,D)$, $(D,L)$ or $(L,D)$.
\end{itemize}
We claim that, for each such array and each setting, the vectors $\psi_X$ of the words $X\in\cC$ with this array and setting form an orthonormal basis of $\cH_0$. First, two such words have no central change. By \cref{sec:matching}, at any displacement in $W$ a slot can display only a blank or the symbol specified for this slot. Thus rule~\ref{rule:group} does not apply, and the joint detection of rule~\ref{rule:pair} requires a pair of symbols that does not occur in the array. Hence no detection occurs, and the vectors are orthogonal. In particular, there are at most $\ell$ such words.

Second, each array of central tags occurs in at most $Q_0^n$ words, by the rank bound for fixed central tags. The $N^n$ arrays together account for $Q^n=N^nQ_0^n$ words, so each array occurs in exactly $Q_0^n$ words. Since there are $(M_{e_1}M_{e_2})^n$ settings and $(M_{e_1}M_{e_2})^n\ell=Q_0^n$, each setting accounts for exactly $\ell$ words with the given array. This proves the claim. We keep one setting fixed from now on, and speak of the \emph{basis} of a single or double marker.

We repeatedly use the following observation. Suppose that a number is assigned to each vector of two orthonormal bases, and that the numbers agree on every nonorthogonal pair of vectors from the two bases. Then the two corresponding diagonal operators are equal, since their matrix elements between vectors of the two bases are equal. For indicator functions, this identifies the projections onto the spans of the selected vectors. The same observation applies within the range of a projection that is diagonal in both bases.

\subsection{Comparing appearances}\label{sec:appearances}

Consider the basis of the single marker with value $\nu\in\cA$ in slot $B$ at site $x$. Let $P^B_\nu(w,i,x)$ be the projection, diagonal in this basis, onto the span of the words in which the marker appears at displacement $w$ from site $i$. Define $P^C_\nu(w,i,x)$ similarly for slot $C$. For fixed $w$, $x$, $\nu$ and slot, these projections are mutually orthogonal and sum to the identity over all $i$, because the marker appears at $w$ from exactly one site.

\paragraph{Changing the value.}
Consider two values whose pair has label $w$, placed in the same slot at the same site $x$. For a nonorthogonal pair of words from the two bases, the only possible detection is by rule~\ref{rule:group}, at a site from which both markers appear at $w$. Hence the two markers appear at $w$ from the same site. By the observation above, and since the pairs with label $w$ connect all of $\cA$, the projections do not depend on $\nu$. We omit this subscript from now on. For $w=0$, the same comparison also forces the patches at $x$ to agree. Applying the observation to the indicator of each patch, we conclude that the projection onto the words with a given patch at the marker site $x$ does not depend on the value of the marker in the chosen slot.

\paragraph{Reversing the displacement.}
We claim that
\begin{equation}\label{eq:recip}
P^B(w,i,x)=P^C(-w,x,i).
\end{equation}
Start with the single marker $D$ in $B$ at $x$. Insert $L$ in $C$ at $i$, and then change this $L$ to $D$. In the first comparison, the only possible detection is that of the central change between $\blank$ and $L$ at $i$. If the first marker appeared at $w$ from $i$ in exactly one of the two words, then the exception in rule~\ref{rule:double} would disable this detection. In the second comparison, the only possible detection is that of the change between $L$ and $D$ at $i$, and the same argument applies. Hence both comparisons preserve the projection onto the words in which the first marker appears at $w$ from $i$.

If we start instead with the single marker $D$ in $C$ at $i$, then the two symmetric comparisons lead to the same basis, with $D$ in $B$ at $x$ and $D$ in $C$ at $i$. They preserve the projection onto the words in which this marker appears at $-w$ from $x$. In the common basis the two events coincide for every word, since the chosen paths for $w$ and $-w$ give inverse permutations. This proves~\eqref{eq:recip}.

\paragraph{Comparing two displacements.}
Fix $(u,v)\in\cI$ and let $s=v-u$. Compare the single marker $a_{uv}$ in $B$ at $x$ with the single marker $b_{uv}$ in $C$ at $y$. By~\eqref{eq:recip}, the projection $\Gamma=P^C(s,x,y)=P^B(-s,y,x)$ is diagonal in both bases. On its range, the marker in $C$ appears at $s$ from $x$ in the second word, and the marker in $B$ appears at $-s$ from $y$ in the first word. This disables the two central detections of rule~\ref{rule:pair}. Hence every nonorthogonal pair in this range has a joint detection. The site from which the first marker appears at $u$ must then coincide with the site from which the second marker appears at $v$, and the two patches at this site must agree. In particular,
\begin{equation}\label{eq:joint}
P^B(u,i,x)\,\Gamma=P^C(v,i,y)\,\Gamma\qquad\text{for every site }i.
\end{equation}

Take $u=v=w$ and $x=y$. Then $\Gamma=I$, so the two slots give the same projections, which we denote by $P(w,i,x)$. Taking $w=0$ also shows that the projection onto the words with a given patch at the marker site is the same for the two slots. Thus the projections for appearances and for patches at the marker site can be read in the basis of any single marker at the given site.

\subsection{Transporting the tiles}\label{sec:transport}

On $\cH=\cH_0^{\oplus n}$, define the block operator $\mathsf T_w=(P(w,i,x))_{i,x=1}^n$ for each $w\in W$. The projections in each column are mutually orthogonal and sum to the identity, and by~\eqref{eq:recip} the same holds in each row. Hence $\mathsf T_w$ is unitary, $\mathsf T_{-w}=\mathsf T_w^*$ and $\mathsf T_0=I$. For $(u,v)\in\cI$, summing~\eqref{eq:joint} over $x$ gives
\[
\sum_xP(u,i,x)P(v-u,x,y)=\sum_xP(v,i,y)P(v-u,x,y)=P(v,i,y)
\]
for all sites $i,y$. Hence $\mathsf T_u\mathsf T_{v-u}=\mathsf T_v$. In particular, $U=\mathsf T_{e_1}$ and $V=\mathsf T_{e_2}$ satisfy $UV=\mathsf T_{e_1+e_2}=VU$.

For a function $z:\cT\to\R$ and $w\in\{0,e_1,e_2\}$, let $Z_{w,i}(z)$ be the operator that is diagonal in the basis of a single marker at site $i$, with entry equal to the value of $z$ at the tile displayed at $w$ from $i$. By the comparisons of patches, this operator does not depend on the slot or value of the marker. Let $Z_w(z)=\bigoplus_iZ_{w,i}(z)$ and $Z(z)=Z_0(z)$. We claim that
\begin{equation}\label{eq:transport}
Z_w(z)=\mathsf T_wZ(z)\mathsf T_w^*.
\end{equation}

Fix sites $i$ and $j$, and use the joint comparison with $(u,v)=(0,w)$ and $(x,y)=(i,j)$. Here $\Gamma=P(w,i,j)$. On its range, the site of the joint detection has to be $i$, since the first marker appears at displacement $0$ only from $i$. Thus the two patches at $i$ agree for every nonorthogonal pair in this range. In the second word, the tile displayed at $w$ from $i$ is the central tile at $j$, because following the path for $w$ from $i$ leads to the unique marker, which is at $j$. Hence the entry of $Z_{w,i}(z)$ for the first word equals the entry of $Z_{0,j}(z)$ for the second word. Both operators commute with $\Gamma$, since each is diagonal together with $\Gamma$ in one of the two bases. Applying the observation of \cref{sec:bases} within the range of $\Gamma$ gives $Z_{w,i}(z)P(w,i,j)=P(w,i,j)Z_{0,j}(z)$. This is the $(i,j)$ block of $Z_w(z)\mathsf T_w=\mathsf T_wZ(z)$, which proves~\eqref{eq:transport}.

For each tile $\tau$, let $P_\tau=Z(z)$, where $z$ is the indicator function of $\tau$. By~\eqref{eq:transport}, $UP_\tau U^*$ and $VP_\tau V^*$ are the corresponding operators $Z_{e_1}(z)$ and $Z_{e_2}(z)$. In each summand of $\cH$, the three families are diagonal in the same marker basis, and each basis vector reads an allowed patch. Hence $\cH,U,V$ and $(P_\tau)_{\tau\in\cT}$ form an operator representation. Each of the $a$ sites of type $1$ contributes $\ell$ to $\tr Z(f)$, and every other site contributes zero. Since $\dim\cH=n\ell$, the fraction of the representation is $a/n$.

\section{Making the Rank Bound Equal to the Capacity}\label{sec:capacity}

By \cref{sec:honest,sec:markers}, both properties of \cref{lem:interface} hold when attaining schedules are replaced by the schedules for which $X_1,X_0$ admit a full code. To complete the proof, we turn the upper bound $Q$ into a capacity while preserving these schedules. We adapt the argument of \citet{Goel} for a single graph to products of different graphs.

\subsection{Joins and auxiliary graphs}\label{sec:joins}

Let $mX$ denote the disjoint union of $m$ copies of a graph $X$. Let $X\vee X'$ denote the \emph{join} of $X$ and $X'$, obtained from their disjoint union by adding all edges between them. Suppose that $X$ and $X'$ have fitting matrices of ranks at most $\kappa$ and $\kappa'$ over a common field. Their direct sum shows that the disjoint union of $X$ and $X'$ has fitting rank at most $\kappa+\kappa'$. The join has fitting rank at most $\max(\kappa,\kappa')$. To see this, factor each of the two matrices as a product of row vectors and column vectors in dimension $\max(\kappa,\kappa')$, padding by zeros. Combining the two factorizations gives valid entries within each side, and the entries between the two sides are unrestricted. The following lemma is proved by \citet{Goel} for powers of a single join. We give the proof for the mixed products that we need.

\begin{lemma}\label{lem:join}
Let $\kappa,n\ge 1$ be integers. For $1\le i\le n$, let $A_i$ and $B_i$ be graphs that have fitting ranks at most $\kappa$ and strictly less than $\kappa$, respectively, over a common field. If a code in the strong product of the joins $A_1\vee B_1,\ldots,A_n\vee B_n$ has size $\kappa^n$, then at every site $i$ all its words use vertices of $A_i$.
\end{lemma}

\begin{proof}
For each join, combine factorizations of the two fitting matrices in dimension $\kappa$ as above. The column vectors of the vertices of $B_i$ then lie in a proper subspace $\cK_i$ of the $\kappa$-dimensional space. For a word $X$ of the code, let $\mathbf r_X$ and $\mathbf c_X$ be the tensor products of the row vectors and the column vectors of its letters. Then $\mathbf r_X\mathbf c_{X'}$ is $1$ if $X=X'$ and $0$ otherwise. Since the code has $\kappa^n$ words, the vectors $\mathbf r_X$ and $\mathbf c_X$ form dual bases, so $\sum_X\mathbf c_X\mathbf r_X=I$.

Fix a site $i$, and let $A$ be the sum of $\mathbf c_X\mathbf r_X$ over the words $X$ that use a vertex of $B_i$ at site $i$. Let $S$ be an invertible matrix. Replace the column vector $\mathbf c$ of each vertex of $B_i$ by $S\mathbf c$, and its row vector $\mathbf r$ by $\mathbf rS^{-1}$. The result is again a factorization of a fitting matrix of the join, so the sum over all words is still the identity. The terms outside $A$ do not change, and hence neither does $A$. Therefore, the image of $A$ lies in the tensor product of $S\cK_i$ at site $i$ with the full spaces at the other sites, for every invertible $S$. Since $\cK_i$ is a proper subspace, we can choose $S$ such that $S\cK_i$ lies in any given coordinate hyperplane. The intersection of all coordinate hyperplanes is zero, so $A=0$. However, $A\mathbf c_X=\mathbf c_X\ne 0$ for every word $X$ included in the sum. Hence there are no such words.
\end{proof}

We also use the following pair of auxiliary graphs constructed by \citet{Goel}.

\begin{lemma}\label{lem:aux}
One can effectively construct graphs $D_*,B_*$ and positive integers $\delta,\beta$ with the following properties.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item Over $\F_{41}$, the fitting ranks of $D_*$ and $B_*$ are at most $\delta$ and $\beta$, respectively, and $\alpha(B_*)=\beta$.
\item Over $\F_{83}$, the fitting rank of $D_*$ is strictly less than $\delta$.
\item The graph $D_*\boxtimes B_*$ has a code of size $\delta\beta$.
\end{enumerate}
\end{lemma}

\subsection{The final graphs}\label{sec:final}

Choose a positive integer $m$ such that $\gamma=\delta/(\delta+m\beta)<1/4$. For $t\in\{0,1\}$, let
\[
J_t=(\delta X_t)\vee(QD_*),\qquad J_t'=(\beta X_t)\vee(QB_*),\qquad G_t=J_t\sqcup mJ_t',\qquad K=Q(\delta+m\beta),
\]
where $\sqcup$ denotes disjoint union. Over $\F_{41}$, the fitting ranks of $J_t$, $J_t'$ and $G_t$ are at most $\delta Q$, $\beta Q$ and $K$, respectively. In particular, every code on $n$ sites that uses the graphs $G_1,G_0$ has size at most $K^n$.

\paragraph{Codes of size $K^n$.}
Fix a product on $n$ sites with prescribed types. We claim that it has a code of size $K^n$ for the graphs $G_1,G_0$ if and only if it has a full code for the graphs $X_1,X_0$. The \emph{pattern} of a word specifies, at each site, whether the letter belongs to $J_t$ or to one of the $m$ copies of $J_t'$, and to which copy. Words with different patterns are never confusable. If a pattern has $j$ sites that use $J_t$, then by the rank bounds a code whose words all have this pattern has size at most
\begin{equation}\label{eq:pattern}
(\delta Q)^j(\beta Q)^{n-j}.
\end{equation}
The sum of these bounds over all patterns is $K^n$. Given a full code for $X_1,X_0$, we attain each of these bounds by using the graphs $\delta X_t$ and $\beta X_t$ and choosing the index of the copy of $X_t$ freely at each site. This gives a code of size $K^n$.

Conversely, a code of size $K^n$ attains~\eqref{eq:pattern} for every pattern. In particular, it contains $(\delta Q)^n$ words whose pattern uses $J_t$ at every site. Over $\F_{83}$, the graph $\delta X_t$ has fitting rank at most $\delta Q$, and $QD_*$ has fitting rank strictly less than $\delta Q$. By \cref{lem:join} with $\kappa=\delta Q$, all these words use only vertices of $\delta X_t$. Split them according to the $\delta^n$ choices of the copy of $X_t$ at each site. Each class has at most $Q^n$ words, so each class has exactly $Q^n$ words and gives a full code for $X_1,X_0$.

\paragraph{Capacity.}
We use the pairing and binomial tail argument of \citet{Chen}, with the estimate used by \citet{Goel}. Every pattern with $j\le n-j$ attains~\eqref{eq:pattern}, regardless of the tile system. To see this, pair each site that uses $J_t$ with a distinct site that uses $J_{t'}'$. Use a code of size $\delta\beta$ in $D_*\boxtimes B_*$ for each pair, and a code of size $\beta$ in $B_*$ at every unpaired site. The $Q$ independent choices of a copy at each site contribute the remaining factor $Q^n$.

If we normalize the bounds~\eqref{eq:pattern} by $K^n$, then $j$ has the binomial distribution with parameters $n$ and $\gamma$. The total weight of the remaining patterns is $\Pr[j>n/2]\le 2^n\gamma^{n/2}=(2\sqrt\gamma)^n$. Now let $a,b\in\N_0$ with $n=a+b>0$. For every positive integer $k$, applying this bound to $kn$ sites gives
\[
\bigl(1-(2\sqrt\gamma)^{kn}\bigr)K^{kn}\le\alpha\bigl(G_1^{\boxtimes ka}\boxtimes G_0^{\boxtimes kb}\bigr)\le K^{kn}.
\]
Since $2\sqrt\gamma<1$, taking $k$th roots and letting $k$ tend to infinity gives $\Theta(G_1^{\boxtimes a}\boxtimes G_0^{\boxtimes b})=K^n$.

\paragraph{Connectivity.}
Let $G$ and $H$ be obtained from $G_1$ and $G_0$, respectively, by adding a vertex adjacent to all other vertices. These graphs are connected. In any code, replacing every occurrence of an added vertex by a fixed original vertex of the same graph preserves the property that distinct words are not confusable, since a coordinate in which one of two words uses an added vertex cannot distinguish them. Hence the independence numbers of all products are unchanged. The capacity identity~\eqref{eq:identity} also holds for $a=b=0$, where both sides equal $1$. Since $K\ge 2$, this completes the proof of \cref{lem:interface}, and hence of \cref{thm:main}.

\section{Open Questions}\label{sec:open}

For two graphs that satisfy the capacity identity~\eqref{eq:identity}, the set of attaining schedules is an additive submonoid of $\N_0^2$. \citet{GanzSchedules} realizes all semilinear submonoids, and \cref{cor:ganz} gives one that is not semilinear.

\begin{open}\label{open:sets}
Which additive submonoids of $\N_0^2$ are the sets of attaining schedules of two graphs that satisfy the capacity identity?
\end{open}

The graphs in our construction are explicit but very large, since they encode a universal computation together with all records of the ports.

\begin{open}\label{open:small}
Are there two graphs with a small number of vertices, such as at most $100$ in total, for which the problem in \cref{thm:main} is undecidable?
\end{open}

Finally, \cref{thm:main} concerns graphs whose capacity is known. The computability of the capacity itself remains open~\citep{BocheDeppe}.

\begin{open}\label{open:capacity}
Is there an algorithm that, given a graph $G$ and a rational number $\varepsilon>0$, computes a rational number within $\varepsilon$ of $\Theta(G)$?
\end{open}

\renewcommand{\bibfont}{\raggedright}
\bibliography{fixed-channels}
\end{document}